\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Geometry and physical scalar curvature from three calibrated scalar-wave channels},pdfauthor={Lin Tao},pdfsubject={Continuous and finite-record precision with an unknown continuous scalar potential},pdfkeywords={inverse problems, Klein--Gordon equation, optical metric, minimax stability}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\norm}[1]{\left\|#1\right\|_\infty}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\R}{\mathbb R}
\newcommand{\Ptwo}{\mathcal P_2}
\newcommand{\D}{\mathcal D}

\title{Geometry and physical scalar curvature from three calibrated scalar-wave channels\\[3pt]\large Continuous and finite-record precision with an unknown continuous scalar potential}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ORCID: 0009-0004-1291-515X}
\date{27 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We consider a calibrated static spherical shell with metric
$A(x)^2(-\dd t^2+\dd x^2)+r(x)^2\dd\Omega^2$, two unknown positive $C^2$
functions, and an unknown shared real continuous scalar potential with only a sup-norm bound. Each channel is one fixed mass and spherical harmonic of a minimally coupled Klein--Gordon field, excited by a causal finite-energy Dirichlet ramp and read by its normal derivative through the double optical distance. Every fixed pair of admissible channels admits distinct physical metrics with identical exact records, whereas the three channels with mass-squared/angular labels $(\mu_0,0),(\mu_0+\Delta,0),(\mu_0,1)$ identify both metric functions and the nuisance exactly. Under a fixed nondegenerate collar prior the deterministic minimax joint sup-norm geometry risk is comparable to $\min\{1,\sqrt{\delta/\Delta}\}$ uniformly in the absolute trace error $\delta$ and mass-squared gap $\Delta$. The analytic ingredient is a nonlinear two-potential ramp identity and a derivative-free bound for the second spatial derivative of its averaged tail, including the product of the two scattering tails. It gives equivalence of the full trace distance and the norm of the signed anchored double primitive of the reduced-potential difference. The lower bound uses exact compact compensation of the common radial potential, rather than a Born approximation. The physical Ricci scalar is exactly identified but has order-one minimax risk at every positive noise level on the bare $C^2$ prior. A fixed positive $C^{2,\alpha}$ cap, $0<\alpha\le1$, restores the sharp scalar risk $\min\{1,(\delta/\Delta)^{\alpha/(4+\alpha)}\}$, both pointwise on a calibrated interior sphere and in supremum loss. For $n$ predetermined scalar time tags per channel, with $p=\alpha/(4+\alpha)$ and $z=\delta/\Delta$, the full-prior supremum risk lies between fixed multiples of $\min(1,\max((n+1)^{-\alpha},z^p))$ and $\min(1,\max(n^{-2p},z^p))$. The upper is gap-uniform and comes from a relative Lipschitz averaged-kernel estimate and nodal Volterra stability. The sharper upper $\min(1,\max(n^{-\alpha},z^p))$ holds in the fixed-reference reduced-potential restriction (matching for $q_0=\mu_0$ with slack); the sharp full-prior finite-record rate remains unresolved. The curvature separation is realized by an exact physical conformal compensation. No noisy stability of the nuisance is asserted.
\end{abstract}

\section{Introduction}
A spherically symmetric static metric generally contains two independent radial functions in optical coordinates. Angular wave propagation can constrain the optical radius, but it need not constrain the conformal factor. A second physical mass changes the reduced radial potential in another direction. The presence of an arbitrary ordinary scalar potential, shared by probes within a world, makes the counting question nontrivial: the reduced equation also contains a geometric second derivative. Simply counting scalar coefficients does not establish the existence of physical indistinguishable worlds, and differentiating a noisy response need not be a legitimate stable operation.

We study an inner-sphere observation over a fixed round-trip time with one known ramp, not an entire Dirichlet-to-Neumann operator as data. Classical half-line boundary control supplies a natural context for the traveling front and causal response kernel \cite{mikhaylov}. Fixed-energy angular scattering of massless Dirac fields identifies optical warped metrics in other settings \cite{daude2010,daudegobin}. Conformal ambiguities for partial wave data are also known \cite{liimatainen}. Our question is different: what is the minimal number of fixed mass/angular channels for this two-function scalar model with a common nuisance, and what worst-case precision is possible for the geometry and its physical scalar curvature with bounded errors?

The proof has three parts. First, the physical normal read is converted by known collar factors into an actual radial ramp trace. Second, a uniform signed-primitive estimate is established for arbitrary continuous reduced potentials in a sup ball, without a derivative bound. This is important because an unaveraged characteristic tail already has a pure second derivative proportional to the potential derivative at the wavefront. Third, channel differences cancel the common radial and nuisance terms before interpolation. A compact geometric perturbation with an exactly compensated nuisance tests the resulting information bound. For curvature we refine this same compensation to separate an invariant scalar at a prescribed optical sphere, and interpolate the signed primitives through fourth differences to control the full metric two-jet under a positive Hölder cap. A finite-dimensional topological argument gives the noiseless predetermined-tag supremum lower bound. We further prove a gap-uniform finite-record upper bound on the rough-nuisance prior by subtracting physical species before estimating interpolation errors. A weighted nodal Volterra argument isolates the remaining relative nuisance term and proves a sharp comparison on the fixed-reference restriction. All inverse estimates needed here are proved below.

\section{Calibrated shell and physical channels}
\subsection{Prior and experiment}
Fix $R,L>0$ and write $r_0(x)=R+x$. On $[0,L]$ use
\begin{equation}\label{metric}
 g=A(x)^2(-\dd t^2+\dd x^2)+r(x)^2\dd\Omega^2 .
\end{equation}
Here $A,r$ are positive $C^2$ functions. The prior has fixed positive lower bounds $A_{\min},r_{\min}$ and finite $C^2$ caps, including $A\le A_{\max}$ and $|r''|\le R_2$. Both functions agree with $1,r_0$ on two fixed collars $[0,l_-]$ and $[L-l_+,L]$, with $l_-,l_+>0$ and $l_-+l_+<L$. The free interior contains an open interval. A single real function $V\in C[0,L]$ obeys $\norm V\le V_{\max}$ and $\mu_0+V>0$; no derivative cap or common modulus of continuity is imposed on $V$.

The allowed masses squared are $\mu_0>0$ and $\mu_0+\Delta$ with $0<\Delta\le\Delta_0$, where $\mu_0,\Delta_0$ are fixed. A channel consists of one such mass and one spherical harmonic of integer degree $\ell\ge0$; the magnetic index is immaterial for the radial equation. We use the same fixed ramp in each channel. The prior is fixed independently of $\Delta$ and noise. For the lower and noninjectivity results we assume genuine slack: there are $\rho_g,\rho_V>0$ such that collar-preserving geometries with
\[
 \|A-1\|_{C^2}+\|r-r_0\|_{C^2}\le\rho_g,
 \qquad \norm V\le\rho_V,\qquad \mu_0+V\ge\mu_0/2
\]
are admissible (with positive geometry). The constants may be decreased to ensure all original caps. This is a nondegenerate near-flat prior; it does not require all allowed geometries to be perturbations of arbitrarily small size. A zero-slack prior that fixes a coefficient or forbids compensation is not covered by the lower bounds. Upper bounds and injectivity require only the stated caps and positivity.

The inner sphere fixes the areal radius $R$ and the proper static clock $t$. Radial null rays have slopes $\dd t=\pm\dd x$; the optical coordinate is measured from the inner sphere. Thus the comparison is in a fixed physical gauge with no free radial translation or clock rescaling. We use zero past and no incoming waves. Extend the metric flat beyond the outer collar and $V$ continuously and boundedly past $L$; the causal result below shows that continuation does not affect the observation. For our lower examples one can use the same flat exterior and zero exterior nuisance.

\subsection{Minimal Klein--Gordon reduction}
With signature $(-+++)$ and $\Box_g=|g|^{-1/2}\partial_a(|g|^{1/2}g^{ab}\partial_b)$, the equation is
\[
 (\Box_g-\mu-V)\Phi=0.
\]
The density is $A^2r^2\sin\vartheta$. Substitution into the divergence yields
\[
 A^2\Box_g\Phi=-\Phi_{tt}+r^{-2}\partial_x(r^2\partial_x\Phi)
                      +(A^2/r^2)\Delta_{S^2}\Phi .
\]
Take a normalized real harmonic $Y$ with $\int_{S^2}|Y|^2\dd\Omega=1$ and
$-\Delta_{S^2}Y=\lambda_\ell Y$, $\lambda_\ell=\ell(\ell+1)$.
Complex harmonics give the same formula with conjugate projection. Substituting $\Phi=w(t,x)Y/r(x)$ gives
$r^2(w/r)_x=rw_x-r'w$ and its derivative $rw_{xx}-r''w$. Thus the exact reduced equation is
\begin{equation}\label{q}
 w_{tt}-w_{xx}+q_{\mu\ell}w=0,
 \qquad q_{\mu\ell}=r''/r+A^2(\mu+V)+\lambda_\ell A^2/r^2 .
\end{equation}
No conformal coupling is assumed. There is no $A'$ term from the two-dimensional conformal base; $r''/r$ must be retained. For the triple of interest $(\mu_0,0),(\mu_0+\Delta,0),(\mu_0,1)$ a common sup cap is
\begin{equation}\label{Q}
 Q=R_2/r_{\min}+A_{\max}^2(\mu_0+\Delta_0+V_{\max}+2/r_{\min}^2).
\end{equation}
It is independent of the mass gap. Any other fixed angular channel has its own finite cap. There is in general no uniform reduced-potential derivative bound.

\subsection{Physical normalization and finite energy}
Prescribe $\Phi(0,t,\omega)=f(t)Y(\omega)/R$, where $f=0$ for $t<0$, $f(t)=t$ for $0\le t\le2L$, and a fixed smooth later taper makes $f$ compactly supported in $H^1(\R)$. The known derivative jumps at zero, but the drive itself is continuous and is not an impulse. The reduced boundary datum is $w(0,t)=f(t)$.

Let $n=A^{-1}\partial_x$ be the positive-$x$ unit normal and
$M(t)=\int_{S^2}\overline Y\partial_n\Phi(0,t,\omega)\dd\Omega$. Since $A(0)=1$, $r(0)=R$, $r'(0)=1$, the calibrated observation is
\begin{equation}\label{read}
 w_x(0,t)=RM(t)+f(t)/R,\qquad F(q)(t)=w_x(0,t)+f'(t).
\end{equation}
An area integral has a further known factor $R^2$; using the opposite normal changes a known sign. The direct front is $-f'$; remove it using the known input, not a derivative of noisy output. The residual has continuous right value zero at $t=0$. The finite-energy solution and this claim are verified in Section~\ref{sec:kernel}. In particular $\delta$ denotes absolute error in the calibrated continuous record, equivalent to the physical projection error up to fixed factors.

\subsection{Loss and main theorem}
Use calibrated length units and
\[
 d_g((A,r),(\widetilde A,\widetilde r))
 =\max\{\norm{A-\widetilde A},\norm{r-\widetilde r}\}.
\]
The sup norms are on $[0,L]$ except that response norms are on $[0,2L]$. A fixed radius-error scale could be included without changing orders. Denote by $\mathcal R(\delta,\Delta)$ the infimum over deterministic estimators of the supremum of this loss over admissible worlds and errors in the three records
\begin{equation}\label{data}
 Y_i=F(q_i)+e_i,\qquad \max_i\norm{e_i}\le\delta,\quad i=0,M,J ,
\end{equation}
where $0,M,J$ indicate the selected channels in the order above. The errors are arbitrary bounded functions; estimators receive the full continuous-time record, not finitely many values. There is no computational or statistical restriction.

\begin{theorem}[Minimal fixed-channel threshold and sharp joint geometry risk]\label{main}
Under the preceding prior:
\begin{enumerate}
\item The selected triple identifies $A,r,V$ exactly for every $\Delta>0$ in the allowed range. Any three fixed rows $(1,\mu,\lambda_\ell)$ of rank three suffice for exact identification.
\item Under the slack assumption, every fixed pair of admissible individual channels has distinct physical metric worlds with exactly the same pair of calibrated records, even for repeated or otherwise degenerate rows.
\item Under the slack assumption there exist $0<c_*\le C_*<\infty$, depending on fixed prior scales but not on $\delta,\Delta$, such that
\begin{equation}\label{risk}
 c_*\min\{1,\sqrt{\delta/\Delta}\}
 \le\mathcal R(\delta,\Delta)
 \le C_*\min\{1,\sqrt{\delta/\Delta}\},
 \qquad \delta\ge0,\quad 0<\Delta\le\Delta_0 .
\end{equation}
The upper bound does not require slack.
\end{enumerate}
The threshold concerns fixed individual mass/harmonic channels; it is not a statement about composite or adaptive measurements. Exact recovery of $V$ does not imply a noisy sup-norm stability result for $V$.
\end{theorem}

\section{Causal ramp lemma for a sup-bounded continuous potential}\label{sec:kernel}
For a continuous function $h$ on the shell put
\[
 (\Ptwo h)(y)=\int_0^y(y-x)h(x)\dd x .
\]
This is a signed primitive, not the primitive of $|h|$.
\begin{lemma}[Two-potential equivalence]\label{lem:primitive}
For any real $p,q\in C[0,L]$ with $\norm p,\norm q\le Q$, the causal ramp reads satisfy
\begin{equation}\label{primitive}
 c_R\norm{\Ptwo(q-p)}\le\norm{F(q)-F(p)}\le C_R\norm{\Ptwo(q-p)} ,
\end{equation}
where $0<c_R\le C_R<\infty$ depend only on $Q,L$. In particular, equality of exact ramp traces implies equality of potentials on the closed shell. No smallness or derivative premise is needed.
\end{lemma}
We develop the proof in full, treating the closed-triangle edges and the rough-potential limit explicitly.

\subsection{Goursat construction and \texorpdfstring{$C^1$}{C1} control}
For proof only introduce a causal impulse kernel
\[
 G_q(x,t)=\delta_0(t-x)+\mathbf 1_{t\ge x} B_q(x,t),
\]
where $\delta_0$ is the temporal Dirac distribution. Behind the front require $B_{tt}-B_{xx}+qB=0$ and $B(0,t)=0$. The derivative-of-Dirac terms from the front cancel in the wave operator, leaving the coefficient $q(x)+2(B_t+B_x)(x,x)$ at the front. Therefore the required datum is $B(x,x)=-\frac12\int_0^x q(z)\dd z$. With $u=(t+x)/2$, $v=(t-x)/2$ set
\[
 K(u,v)=B(u-v,u+v),\qquad a(u)=-\tfrac12\int_0^u q(z)\dd z .
\]
As $\partial_t^2-\partial_x^2=\partial_u\partial_v$, the equation and boundaries become
\[
 K_{uv}=-q(u-v)K,\qquad K(u,0)=a(u),\qquad K(v,v)=0.
\]
Integrating $K_{uv}$ over $[v,u]\times[0,v]$ gives exactly
\begin{equation}\label{goursat}
 K(u,v)=a(u)-a(v)-\int_v^u\int_0^v q(\alpha-\beta)K(\alpha,\beta)\dd\beta\dd\alpha .
\end{equation}
The measured triangle is $0\le v\le u\le L$. For the $j$th power of the integral operator, enlarge the ordered integration domains separately in $\alpha$ and $\beta$ to the two simplices of side $L$. Each nested coordinate decreases, so its operator sup norm is at most $Q^jL^{2j}/(j!)^2$. The Neumann series is uniformly convergent, and iteration of the homogeneous equation proves uniqueness. For example set
\begin{equation}\label{N}
 N_0=QL e^{QL^2},\qquad N_1=Q/2+2QLN_0.
\end{equation}
Then $|K|\le N_0$. Differentiating only the moving limits in \eqref{goursat} gives
\begin{align}
 K_u&=-q(u)/2-\int_0^v q(u-\beta)K(u,\beta)\dd\beta,\label{Ku}\\
 K_v&=q(v)/2+\int_0^v q(v-\beta)K(v,\beta)\dd\beta
                -\int_v^u q(\alpha-v)K(\alpha,v)\dd\alpha.\label{Kv}
\end{align}
The first partials are continuous on the closed triangle, one-sided at edges, and both bounded by $N_1$. The mixed derivative is directly $-q(u-v)K$. The construction works on any bounded extended triangle. Subtract \eqref{goursat} for two potentials and apply the same bounded inverse: the forcing difference is at most $(L+L^2N_0)\norm{q-p}$. Subtracting \eqref{Ku}--\eqref{Kv} then bounds the first partial differences by a constant times $\norm{q-p}$. In particular uniform smooth approximations imply uniform closed-triangle $C^1$ convergence.

The actual solution is the time convolution $w=G_q*f$:
\begin{equation}\label{sol}
 w(x,t)=f(t-x)+\int_x^t B_q(x,\tau)f(t-\tau)\dd\tau\quad(t\ge x),
\end{equation}
and zero for $t<x$. The distributional equation follows from the front relation and characteristic equation (or by the uniform smooth approximation just established). The boundary is $f$. Uniqueness follows by applying the energy
$\frac12\int(|w_t|^2+|w_x|^2+\kappa |w|^2)\dd x$ with $\kappa>0$ to the homogeneous-boundary difference: its time derivative is $\int (\kappa-q)ww_t\dd x$, bounded by a fixed constant times the energy. The boundary flux vanishes and Gronwall gives zero from the zero initial state. This argument can be applied on causal domains or to the zero-past finite-support solutions on the extended half-line; finite propagation and the no-incoming condition exclude an extra exterior signal. The computation holds for energy solutions by approximation. Formula \eqref{sol} has first weak derivatives locally square-integrable: $f(t-x)$ has that property and the tail and its first derivatives are bounded on finite triangles. Its support at fixed nonnegative time lies in $[0,t]$. Division by positive $r$ and the fixed smooth harmonic preserve finite physical energy (including angular gradient and mass terms, with bounded local metric weights). Thus this is a finite-energy drive although the auxiliary kernel is distributional.

At the boundary, differentiating \eqref{sol} includes the lower-limit term $-B_q(0,0)f(t)=0$. Hence on the measured interval
\begin{equation}\label{Ftail}
 F(q)(t)=\int_0^t B_{q,x}(0,\tau)(t-\tau)\dd\tau ,
\end{equation}
which is continuous and has value zero at the origin.

\subsection{Nonlinear convolution Wronskian and exact tail averages}
First let $p,q$ be smooth. Define a causal time-convolution Wronskian
\[
 W=(\partial_xG_q)*G_p-G_q*(\partial_xG_p).
\]
Convolution, not pointwise multiplication of distributions, is intended; all temporal convolution variables on a bounded interval are restricted by the causal supports. Spatial mixed terms cancel, and using $G_{xx}=G_{tt}+qG$ yields
\[
 W_x=(q-p)G_q*G_p .
\]
The second time derivatives cancel because they commute with convolution. At $x=0$ both kernels are $\delta_0(t)$, so $W(0)*f=F(q)-F(p)$. At any terminal $X>L$ all terms of $W(X)*f$ are supported in $t\ge2X$. Integrate in $x$ to $X$ and convolve with the actual ramp. For $h=q-p$ and $0\le y\le L$ the exact result is
\begin{equation}\label{W}
 D(y):=F(q)(2y)-F(p)(2y)=-\int_0^y h(x)[2(y-x)+E(y,x)]\dd x.
\end{equation}
The minus sign is from the zero terminal contribution, which vanishes in a neighborhood of the entire observation interval. No endpoint half-weight enters: the ramp is continuous at zero and the integrand vanishes at $x=y$.

Write $d=y-x$, $s=2d$ and
$T_j(\theta)=K_j(x+d\theta,d\theta)$ for $j=q,p$. The delta--delta term of the double kernel convolved with $f$ is $s$. The two delta--tail terms are
\[
 \int_0^s(s-z)[B_q(x,x+z)+B_p(x,x+z)]\dd z .
\]
The tail--tail term is the integral of $(s-z-z')B_q(x,x+z)B_p(x,x+z')$ over $z,z'\ge0$, $z+z'\le s$.
Scaling the integration variables by $s$ gives the exact formulas
\begin{align}
 E(y,x)&=s^2U+s^3Z,\label{E}\\
 U&=\int_0^1(1-\theta)[T_q(\theta)+T_p(\theta)]\dd\theta,\label{U}\\
 Z&=\int_0^1\int_0^{1-\eta}(1-\theta-\eta)
 T_q(\theta)T_p(\eta)\dd\theta\dd\eta .\label{Z}
\end{align}
The ramp factor and the Jacobians produce precisely these powers. All arguments have $u\le y\le L$; there is no dependency on the continuation beyond the shell. The full nonlinear product term is indispensable. Uniform convergence from \eqref{goursat}--\eqref{Kv} and \eqref{Ftail} also gives \eqref{W} for continuous potentials.

\subsection{Eliminating uncontrolled potential derivatives}\label{sec:average}
The key issue is not a bound on the unaveraged $K_{uu}$ or $K_{vv}$: indeed $K_{uu}(u,0)=-q'(u)/2$ for smooth $q$. Oscillatory smooth potentials in a sup ball disprove such a uniform bound. We instead estimate $E_{xx}$, at fixed $y$, before taking a rough limit.

Temporarily take smooth $q$, suppress its subscript, and put $S=K_u+K_v$. Differentiate \eqref{Ku} in $u$ and \eqref{Kv} in $v$. Integrate derivative terms in the integration variables, using $q'(u-\beta)=-\partial_\beta q(u-\beta)$ and $q'(\alpha-v)=\partial_\alpha q(\alpha-v)$. One finds
\begin{align}
 K_{uu}&=-q'(u)/2+R_u, & K_{vv}&=q'(v)/2+R_v,\label{pure}\\
 R_u&=[q(u-\beta)K(u,\beta)]_0^v
     -\int_0^v q(u-\beta)S(u,\beta)\dd\beta,\label{Ru}\\
 R_v&=2q(0)K(v,v)-[q(v-\beta)K(v,\beta)]_0^v \notag\\
 &\quad+\int_0^v q(v-\beta)S(v,\beta)\dd\beta
       +[q(\alpha-v)K(\alpha,v)]_v^u \notag\\
 &\quad-\int_v^u q(\alpha-v)S(\alpha,v)\dd\alpha.\label{Rv}
\end{align}
In detail the derivative of the negative integral in \eqref{Ku} gives $-\int(q'K+qK_u)$: the $q'$ integration produces the positive endpoint bracket and the negative $K_v$ integral. The positive integral of \eqref{Kv} has moving upper limit contributing $q(0)K(v,v)$, followed by $\int(q'K+qK_u)$; integration produces the negative bracket and positive $K_v$ term. The negative integral of \eqref{Kv} has moving lower limit contributing another $q(0)K(v,v)$ followed by $\int(q'K-qK_v)$, giving the positive bracket and negative $K_u$ term. The two displayed moving terms vanish by the diagonal datum, not by assuming $q(0)=0$. At $u=v$ the pure derivatives sum to zero, consistent with $K(v,v)=0$ and $K_{uv}(v,v)=0$.

The remainders have no potential derivatives. Conservative bounds are
\[
 |R_u|,|R_v|\le N_2:=6QN_0+4QLN_1,\qquad |K_{uv}|\le QN_0 .
\]
All these remainders are continuous and vary Lipschitz-continuously in the uniform potential topology by the first-partial bounds and difference estimates.

At fixed $y$, the domain in \eqref{U}--\eqref{Z} is fixed, and the $x$ derivative of $T_j$ is
$\D_\theta=(1-\theta)\partial_u-\theta\partial_v$ acting on $K_j$ at its arguments. The coefficients of this operator are independent of $x$. Thus
\begin{align}
 T_{j,xx}&=-\tfrac12(1-\theta)^2q_j'(x+d\theta)
             +\tfrac12\theta^2 q_j'(d\theta)+\mathcal R_j,\label{Txx}\\
 \mathcal R_j&=(1-\theta)^2R_u-2\theta(1-\theta)K_{uv}+\theta^2R_v ,
\end{align}
where $q_j$ is $q$ or $p$. In particular
$|T_j|\le N_0$, $|T_{j,x}|\le N_1$ and
$|\mathcal R_j|\le N_3:=N_2+2QN_0$.

For $d>0$ and any polynomial weight $P$ the exact angle integration is
\begin{equation}\label{angle}
 \int_0^b P(\theta)q_j'(c+d\theta)\dd\theta
 =\frac{[P(\theta)q_j(c+d\theta)]_0^b
          -\int_0^b P'(\theta)q_j(c+d\theta)\dd\theta}{d}.
\end{equation}
For the single-tail term use $b=1$ and either $(c,P)=(x,(1-\theta)^3)$ or $(0,(1-\theta)\theta^2)$. The first has a nonzero lower endpoint $-q_j(x)$; the second vanishes at both ends. The weights have sup at most one and derivatives at most three, giving a bound $5Q/d$ on each right-hand side.

For the product-tail term, differentiate both factors:
\begin{align}
 Z_{xx}=\int_0^1\int_0^{1-\eta}(1-\theta-\eta)
 \big[&T_{q,xx}(\theta)T_p(\eta)
 +2T_{q,x}(\theta)T_{p,x}(\eta)\notag\\
 &+T_q(\theta)T_{p,xx}(\eta)\big]\dd\theta\dd\eta.\label{Zxx}
\end{align}
In the first term hold $\eta$ fixed and apply \eqref{angle} with $b=1-\eta$ and weights $(1-\theta-\eta)(1-\theta)^2$ or $(1-\theta-\eta)\theta^2$. The factor $T_p(\eta)$ is independent of $\theta$, so its derivatives are not introduced by angle integration. In the last term exchange $q,\theta$ with $p,\eta$. The cross term already uses only first partials. These weights vanish on the slanted side of the simplex, while the lower-axis weights are respectively $1-\eta$ and zero; all boundary evaluations are included. The slice at $\eta=1$ has zero integral and zero bracket. The weights and their derivatives satisfy the same uniform bounds irrespective of slice length, so no divergence at the corner or hidden moving-domain term appears.

From \eqref{U}--\eqref{Zxx}, one can use
\begin{align}
 |U|&\le N_0, & |U_x|&\le N_1,
 & |U_{xx}|&\le 2N_3+10Q/d,\label{boundU}\\
 |Z|&\le N_0^2/6, & |Z_x|&\le 2N_0N_1/6,\notag\\[-3pt]
 |Z_{xx}|&\le 2N_0N_3+2N_1^2+10QN_0/d.\label{boundZ}
\end{align}
These intentionally loose estimates are not uniform bounds on $U_{xx},Z_{xx}$ at $d=0$. In the full kernel, $s_x=-2$ gives
\begin{equation}\label{Exx}
 E_{xx}=8U-8sU_x+s^2U_{xx}+24sZ-12s^2Z_x+s^3Z_{xx}.
\end{equation}
The potentially singular powers cancel, since $s^2/d=4d$ and $s^3/d=8d^2$. Inserting the preceding estimates gives, for example,
\begin{align}
 M_*={}&8N_0+16LN_1+8L^2N_3+40QL+8LN_0^2
       +16L^2N_0N_1\notag\\
      &+8L^3(2N_0N_3+2N_1^2)+80QL^2N_0,\label{M}\\
 |E_{xx}|&\le M_* .\notag
\end{align}
The diagonal data $E(y,y)=E_x(y,y)=0$ follow from \eqref{E} and the bounded first derivatives. The diagonal value of the second derivative is
\begin{equation}\label{diag}
 E_{xx}(y,y)=8U(y,y)=4[K_q(y,0)+K_p(y,0)] .
\end{equation}
Every other term of \eqref{Exx} tends uniformly to zero as $d\downarrow0$, including the angle-integrated terms. At $y=0$ this value is zero; at $x=0$ both tails themselves vanish since $u=v$, but their $x$ derivatives need not. At the outer edge the required derivatives are one-sided. No collar condition on the potentials enters this lemma.

\subsection{Uniform approximation and weak derivative limit}
Extend $p,q$ boundedly and continuously past the endpoints (constant extensions suffice) and convolve with nonnegative smooth approximate identities. The resulting $p_n,q_n$ converge uniformly on the needed compact intervals and have the same sup cap. The approximants need not arise from a physical metric: this is a lemma about all reduced potentials. Uniform bounds are independent of their derivatives or the approximation rate.

The closed-triangle $C^1$ convergence of $K_{j,n}$, and the sup convergence of the bounded remainders in \eqref{Ru}--\eqref{Rv}, have already been proved. To see why the singular terms introduce no loss in the limit, replace every instance of $q_j'$ in the single and double angle integrals of $E_{xx}$ by \eqref{angle}. After multiplication by $s^2$ or $s^3$ the right sides are $4d$ or $8d^2$ times bounded endpoint evaluations and angle integrals of $q_j$ against fixed weights. In the product case they additionally contain the bounded other-tail factor. Split each product difference into a difference in one factor times bounded remaining factors. Thus the resulting expressions converge uniformly for $d>0$, with uniform bounds vanishing as $d\downarrow0$; they extend by zero on the diagonal. All regular terms in \eqref{Exx} converge uniformly too. It follows that $E_n,(E_n)_x,(E_n)_{xx}$ converge on the closed triangle to $E,E^{(1)},J$ with $J$ continuous and $|J|\le M_*$. In particular the diagonal identities, including \eqref{diag}, pass to the limit.

For fixed $y>0$ and $\phi\in C_c^\infty(0,y)$, the smooth identity
$\int_0^y E_n\phi''=\int_0^y (E_n)_{xx}\phi$ passes to the uniform limit, identifying $J$ as the weak second derivative in $x$. More strongly, for $0\le a\le b\le y$, both fundamental-theorem identities pass to the limit:
\[
 E(y,b)-E(y,a)=\int_a^b E^{(1)}(y,x)\dd x,
 \qquad E^{(1)}(y,b)-E^{(1)}(y,a)=\int_a^b J(y,x)\dd x .
\]
Continuity of both limits proves that $E$ has two continuous $x$ derivatives (one-sided at the endpoints), with $E_x=E^{(1)}$ and $E_{xx}=J$. This also establishes the endpoint traces required for integration by parts without a hidden smoothness premise. At $y=0$ only the continuous corner value is used. The argument is specific to the averaged kernel; it makes no assertion of pure second derivatives of the unaveraged tail for continuous $q$.

Uniform kernel and first-partial convergence likewise imply convergence of the solutions and boundary residuals on the compact causal domains by \eqref{sol} and \eqref{Ftail}; passing to distributions gives the physical wave equation with the continuous potential, and the energy uniqueness argument applies. Equation \eqref{W} passes by bounded convergence over the causal shell triangle, including the terminal time. No common modulus of continuity over the whole potential class is used.

\subsection{Signed primitive identity and Volterra stability}
Put $H=\Ptwo(q-p)$. Then $H''=q-p$, $H(0)=H'(0)=0$. At fixed $y$,
\[
 \int_0^y H''(x)E(y,x)\dd x
 =[H'E-HE_x]_0^y+\int_0^y H(x)J(y,x)\dd x .
\]
The boundary bracket vanishes at $0$ by anchoring and at $y$ by the two diagonal zeros. Hence \eqref{W} becomes the exact nonlinear two-potential equation
\begin{equation}\label{signed}
 D(y)=-2H(y)-\int_0^y H(x)J(y,x)\dd x .
\end{equation}
All scattering orders of both potentials are retained. The norm of $H$ is of a signed primitive and is not an absolute-potential integral. The triangle inequality yields
$\norm D\le(2+M_*L)\norm H$.
Conversely
\[
 |H(y)|\le\tfrac12\norm D+\tfrac12 M_*\int_0^y |H(x)|\dd x .
\]
The integral Gronwall bound gives $\norm H\le\frac12 e^{M_*L/2}\norm D$. Thus Lemma~\ref{lem:primitive} holds with
\begin{equation}\label{constants}
 c_R=2e^{-M_*L/2},\qquad C_R=2+M_*L .
\end{equation}
If $D=0$, then $H=0$ and $H''=q-p=0$ on the shell, including endpoints by continuity. Exact injectivity is not a claim that differentiating noisy data is stable. This concludes the lemma.

\section{Exact channel threshold}
Define positive geometry coordinates $b=A^2$, $c=A^2/r^2$, and the common term $k=r''/r+bV$. Then
\begin{equation}\label{affine}
 q_{\mu\ell}=k+\mu b+\lambda_\ell c.
\end{equation}
For the selected triple, the three rows $(1,\mu_0,0),(1,\mu_0+\Delta,0),(1,\mu_0,2)$ have determinant $2\Delta$. Lemma~\ref{lem:primitive} determines each continuous reduced potential from its exact individual ramp. The exact formulas are
\begin{align}
 b&=\frac{q_M-q_0}{\Delta}, & c&=\frac{q_J-q_0}{2},\label{bc}\\
 A&=\sqrt b, & r&=\sqrt{b/c}, & V&=\frac{q_0-r''/r}{b}-\mu_0 .\label{reconstruct}
\end{align}
Positive square roots are forced. The exact recovered radius is the true $C^2$ function, so its classical second derivative is determined. The denominator in the angular difference is $\lambda_1-\lambda_0=2$, not the mass gap. The same reasoning with an invertible row matrix applies to any three fixed rank-three rows, without claiming uniform precision across arbitrary angular indices.

\subsection{Physical counterexamples for every pair}
Consider any fixed legal pair of mass/angular labels, denoted $a,b$ as channel indices. Write $\alpha=\mu_b-\mu_a$, $\beta=\lambda_b-\lambda_a$. Start with the flat reference $b_*=1$, $c_*=r_0^{-2}$, $V_*=0$, whose channel-$a$ potential is $q_a^*=\mu_a+\lambda_a c_*$. Fix a nonzero real smooth bump $\varphi$ compactly supported strictly in the free interior. Choose a nonzero vector $(u_*,v_*)$ with $\alpha u_*+\beta v_*=0$, e.g. $(\beta,-\alpha)$ unless both are zero, when $(1,0)$ works (in fixed calibrated units). For a small nonzero $\epsilon$ define
\begin{align}
 b_\epsilon&=1+\epsilon u_*\varphi,& c_\epsilon&=c_*+\epsilon v_*\varphi,\notag\\
 A_\epsilon&=\sqrt{b_\epsilon}, & r_\epsilon&=\sqrt{b_\epsilon/c_\epsilon},\label{aliasgeom}\\
 V_\epsilon&=\frac{q_a^*-\lambda_a c_\epsilon-r_\epsilon''/r_\epsilon}{b_\epsilon}-\mu_a .
 \label{aliasV}
\end{align}
These formulae use the actual geometric radial derivative, not an independent free curvature coefficient. Positivity of $b_\epsilon,c_\epsilon$ holds for sufficiently small $|\epsilon|$ on the compact interval; composition by the smooth functions on fixed positive ranges gives $C^2$ metric deviations bounded by a fixed multiple of $|\epsilon|$. Equation \eqref{aliasV} then gives $\norm{V_\epsilon}=O(|\epsilon|)$ with constants depending on the fixed pair and bump. Both collars are exactly flat with zero nuisance. Decrease $|\epsilon|$ so all geometry and nuisance caps hold and $\norm{V_\epsilon}\le\mu_0/2$. The nuisance is one shared scalar in the changed world and ensures positivity for every allowed mass. In particular the examples belong to the true continuous class.

By substitution $q_{a,\epsilon}=q_a^*$ and
\[
 q_{b,\epsilon}-q_{a,\epsilon}
 =\alpha b_\epsilon+\beta c_\epsilon
 =\alpha+\beta c_*=q_b^*-q_a^* .
\]
Thus both reduced potentials coincide with the reference, and so do the full exact ramp records and the physical projections in \eqref{read}. The worlds may have the same flat exterior and zero exterior nuisance. At a point where $\varphi\ne0$ at least one of $b_\epsilon,c_\epsilon$ differs, hence at least one metric function differs in the calibrated coordinate.

This covers equal mass and different angular degree ($c$ fixed, $b$ varied), distinct mass and equal degree ($b$ fixed, $c$ varied), mixed differences, and identical rows (including merely different magnetic indices). Large but fixed angular degree may necessitate smaller amplitude, which is immaterial for exact noninjectivity. One channel cannot do better than a repeated pair. This proves the exact threshold among fixed individual mass/harmonic ramps.

\section{Sharp deterministic geometry accuracy}
\subsection{Upper bound: subtract signed primitives first}
Suppose two worlds are compatible with the same data \eqref{data}. Use $\mathfrak d$ to denote their difference. The clean response difference in each channel is at most $2\delta$, so \eqref{primitive} gives $\norm{\Ptwo\mathfrak d q_i}\le2\delta/c_R$ with the common uniform cap \eqref{Q}. By subtracting the two mass rows and the two angular rows within each world and using linearity,
\begin{equation}\label{primbc}
 \norm{\Ptwo\mathfrak d b}\le\frac{4\delta}{c_R\Delta},
 \qquad
 \norm{\Ptwo\mathfrak d c}\le\frac{2\delta}{c_R}.
\end{equation}
The common term $k$, including the radial curvature contribution, cancels exactly. No estimate of the sup norm of an individual rough $q_i$ is needed.

Let $g=\mathfrak d b$ or $\mathfrak d c$, $S_g=\norm{\Ptwo g}$. The fixed geometry caps, products, and positive denominators give $\norm{g''}\le B$ for a fixed finite $B$, and $g=0$ on both collars. At every free-interior point $x$, let $0<h\le\min(l_-,l_+)$ and $H_g=\Ptwo g$. Since $H_g''=g$,
\[
 \frac{H_g(x+h)-2H_g(x)+H_g(x-h)}{h^2}
 =\int_{-h}^{h}\frac{h-|z|}{h^2}g(x+z)\dd z.
\]
The triangular weight integrates to one, its first moment is zero, and its second moment is $h^2/6$. Taylor's formula with bounded second derivative therefore yields
\begin{equation}\label{interp}
 |g(x)|\le 4S_g/h^2+B h^2/12 .
\end{equation}
On the collars $g=0$. For sufficiently small $S_g>0$, choose $h=S_g^{1/4}$ in fixed units; it satisfies the fixed clearance condition. Otherwise use the prior sup cap on $g$. If $S_g=0$, $g=H_g''=0$. This yields
$\norm g\le C_I\min\{1,\sqrt{S_g}\}$ for a fixed $C_I$. Only the geometry coefficients have been differentiated, not the nuisance or the rough potentials.

The maps $(b,c)\mapsto\sqrt b,\sqrt{b/c}$ are Lipschitz on a compact positive rectangle containing all prior values. Consequently \eqref{primbc} and \eqref{interp}, using $\delta\le\Delta_0(\delta/\Delta)$, give
\[
 d_g\le C_*\min\{1,\sqrt{\delta/\Delta}\}
\]
for any two compatible worlds. Choose one compatible physical world when the set is nonempty, returning its geometry, and use an arbitrary fixed reference output otherwise. True observations always have a compatible world; deterministic feasibility selection does not require compactness, attainment of a minimization, or a statistical measurability constraint. The diameter bound proves the upper bound in \eqref{risk}, including exact recovery at $\delta=0$. The optical coefficient $c$ alone has gap-independent upper error of order $\min(1,\sqrt\delta)$; the joint risk still incurs the mass-gap penalty.

\subsection{Lower bound: compact compensation in the conformal direction}
Fix $x_*$ and $0<h_0\le1$ such that $[x_*-h_0,x_*+h_0]$ lies strictly inside the free interior. Choose a real nonzero $\psi\in C_c^\infty(-1,1)$, with $\psi''\not\equiv0$. Define, for $0<h\le h_0$,
\begin{align}
 e_h(x)&=\gamma h^2\psi''((x-x_*)/h),\notag\\
 b_h&=1+e_h,& c_h&=r_0^{-2},& A_h&=\sqrt{b_h},& r_h&=r_0 A_h.\label{lowergeom}
\end{align}
Here $\gamma>0$ is a fixed small amplitude, independent of $h,\Delta,\delta$. Then
\[
 \norm{e_h}\le\gamma h^2\norm{\psi''},\qquad
 \norm{e_h'}\le\gamma h\norm{\psi'''},\qquad
 \norm{e_h''}\le\gamma\norm{\psi''''}.
\]
Choose $\gamma$ sufficiently small for $b_h\in[1/2,3/2]$. Writing $B_h=\sqrt{b_h}$, direct differentiation gives
\[
 B_h'=b_h'/(2B_h),\qquad B_h''=b_h''/(2B_h)-(b_h')^2/(4B_h^3),
 \qquad
 \frac{r_h''}{r_h}=\frac{B_h''}{B_h}+\frac{2B_h'}{r_0 B_h}.
\]
Thus all metric $C^2$ deviations and $\norm{r_h''/r_h}$ are bounded by fixed multiples of $\gamma$ (decrease $\gamma$ below one). Smooth compact support gives exact collar agreement. Set one shared compensator
\begin{equation}\label{lowerV}
 V_h=\frac{\mu_0-r_h''/r_h}{b_h}-\mu_0
     =-\frac{\mu_0 e_h+r_h''/r_h}{b_h}.
\end{equation}
It is smooth for each $h$, zero outside the bump and bounded by $C_V\gamma$ with $C_V$ fixed. Choose $\gamma$ smaller once so that the metric deviations meet the $C^2$ slack, $C_V\gamma\le\rho_V$, and $C_V\gamma\le\mu_0/2$. Then every effective mass squared is at least $\mu_0/2$. The nuisance can have increasingly rapid derivatives, which are permitted; imposing a derivative cap would change the experiment.

Relative to the flat world, substitution of \eqref{lowergeom}--\eqref{lowerV} into \eqref{q} gives the exact relations
\[
 q_{0,h}=\mu_0=q_{0,*},\qquad
 q_{J,h}=\mu_0+2r_0^{-2}=q_{J,*},\qquad
 q_{M,h}-q_{M,*}=\Delta e_h .
\]
The reference and angular traces agree exactly. For the remaining channel the signed anchored double primitive is exactly
\begin{equation}\label{compact}
 (\Ptwo (\Delta e_h))(y)=\Delta\gamma h^4\psi((y-x_*)/h).
\end{equation}
Indeed the second derivative equals $\Delta e_h$ and value and first derivative vanish at the anchor $0$. Both moments cancel; the primitive vanishes again past the bump. By the full nonlinear upper estimate of Lemma~\ref{lem:primitive}, the entire trace difference, including late scattering within $[0,2L]$, is bounded by $C_1\Delta h^4$, where $C_1=C_R\gamma\norm\psi>0$. No Born approximation, or assumption that the trace itself has compact bump support, is made; in particular no remainder independent of $\Delta$ survives.

At a point maximizing $|\psi''|$ the lapse difference alone gives
\[
 d_g\ge\norm{A_h-1}\ge
 c_0 h^2,\qquad c_0=\frac{\gamma\norm{\psi''}}{\sqrt{3/2}+1}>0 .
\]
For $\delta>0$ choose $h=\min\{h_0,(2\delta/(C_1\Delta))^{1/4}\}$. The two exact three-trace vectors then have midpoint data compatible with both under the same deterministic error cap. For any deterministic estimator at that observation the triangle inequality forces at least half the metric separation in one world. Writing $z=\delta/\Delta$,
\[
 h^2=\min\{h_0^2,\sqrt{2/C_1}\sqrt z\}
 \ge\min\{h_0^2,\sqrt{2/C_1}\}\min\{1,\sqrt z\}.
\]
Thus one may take $c_*=\frac12 c_0\min\{h_0^2,\sqrt{2/C_1}\}$. The lower bound holds for every joint path, with saturation at a fixed nonzero ambiguity for large relative noise. At zero noise it is trivial and the upper bound is exact. This completes Theorem~\ref{main}. The same lower construction works on any fixed nonempty open target inside the free interior by placing the bump there.

\section{Physical scalar curvature: exact recovery and finite precision}\label{sec:curvature}
\subsection{Target, regularity and minimax statements}
Let $I=(l_-,L-l_+)$ be the free interior. Denote the four-dimensional
Ricci scalar of \eqref{metric} by $\mathcal S_g$, using the Riemann
sign convention in which the unit two-sphere has scalar curvature $+2$.
A prescribed $x_*\in I$ designates a physical static sphere by its
calibrated optical distance from the inner boundary. Spherical
symmetry makes the scalar independent of angle; this is not an
evaluation at an unknown coordinate or a change of radial gauge.
We consider absolute loss at $x_*$, or supremum loss on $I$ (more
generally on a fixed subset containing such a point). The upper bounds
will hold on the entire closed shell.

In addition to the bare $C^2$ prior of Section 2, consider its
intersection with
\begin{equation}\label{holdercap}
 [A'']_\alpha+[r'']_\alpha\le K_\alpha,
 \quad [v]_\alpha=\sup_{x\ne y\in[0,L]}
 \frac{|v(x)-v(y)|}{|x-y|^\alpha},
 \qquad 0<\alpha\le1,quad K_\alpha>0.
\end{equation}
The original caps on lower jets remain fixed. At $\alpha=1$ the
second derivatives are Lipschitz; no third derivative is required.
The cap is independent of $\delta,\Delta$. If expressed as a total
norm bound, a fixed positive neighborhood of the flat metric must
remain admissible for the matching lower bound. Neither prior imposes
a common modulus of continuity or a derivative cap on $V$.

Let $\mathcal R_{\rm curv,0}$ and $\mathcal R_{\rm curv,\alpha}$ denote the
deterministic minimax scalar risks on these two priors, respectively,
with the same three calibrated data \eqref{data}. The infimum is over
all deterministic estimators, with no computational or statistical
restriction, and the supremum over admissible worlds and errors.

\begin{theorem}[Exact versus stable scalar curvature]\label{thm:curv}
For either loss just specified and all $0<\Delta\le\Delta_0$:
\begin{enumerate}
\item At $\delta=0$ both risks vanish.
\item On the bare $C^2$ prior with the positive slack of Section 2,
there are fixed $a_0,B_0>0$ such that
\begin{equation}\label{barecurv}
 a_0\le\mathcal R_{\rm curv,0}(\delta,\Delta)\le B_0
 \qquad(\delta>0).
\end{equation}
The inverse curvature map is discontinuous at the flat record even
at a prescribed interior sphere.
\item With \eqref{holdercap} and the same positive slack, there are
fixed $a_\alpha,B_\alpha>0$ such that, for $\delta\ge0$,
\begin{equation}\label{curvrisk}
 a_\alpha\min\{1,(\delta/\Delta)^{\alpha/(4+\alpha)}\}
 \le\mathcal R_{\rm curv,\alpha}(\delta,\Delta)
 \le B_\alpha\min\{1,(\delta/\Delta)^{\alpha/(4+\alpha)}\}.
\end{equation}
\end{enumerate}
Constants may depend on the fixed prior, $\alpha,K_\alpha$, and target
clearance, but not on noise or mass gap. The upper results do not
require slack. In \eqref{barecurv}, order one is a prior-dependent
curvature scale, not a universal numerical scalar value.
\end{theorem}

\subsection{Full scalar formula and conformal specialization}
Put $u=\log A$. In coordinates $(t,x,\vartheta,\varphi)$ the
nonzero base connection coefficients are
$\Gamma^t_{tx}=\Gamma^t_{xt}=u'$ and
$\Gamma^x_{tt}=\Gamma^x_{xx}=u'$. For sphere indices $i,j$ and
unit sphere metric $\sigma$, the mixed coefficients are
$\Gamma^i_{xj}=\Gamma^i_{jx}=(r'/r)\delta^i_j$ and
$\Gamma^x_{ij}=-e^{-2u}rr'\sigma_{ij}$; the intrinsic sphere
connection is unchanged. Substitution in the Ricci definition gives
\begin{align*}
 R_{tt}&=u''+2u'r'/r,&
 R_{xx}&=-u''-2r''/r+2u'r'/r,\\
 R_{\vartheta\vartheta}&=1-e^{-2u}(rr''+(r')^2),&
 R_{\varphi\varphi}&=\sin^2\vartheta\,R_{\vartheta\vartheta}.
\end{align*}
Off-diagonal entries vanish. The opposite signs of the inverse
time and radial components cancel the $u'r'$ contributions.
Consequently
\begin{equation}\label{scalarfull}
 \boxed{\displaystyle
 \mathcal S_g=\frac{2}{r^2}-\frac1{A^2}
  \left(2u''+4\frac{r''}{r}+2\frac{(r')^2}{r^2}\right),\quad
 u''=\frac{A''}{A}-\frac{(A')^2}{A^2}.}
\end{equation}
Equivalently the pseudo-Riemannian warped-product scalar formula
\cite[Prop.~2.6(1)]{dobarro} gives
$\mathcal S_B+2/r^2-4\Box_B r/r-2|\nabla_B r|^2/r^2$ for the
base $g_B=e^{2u}(-\dd t^2+\dd x^2)$. Here
$\mathcal S_B=-2e^{-2u}u''$, $\Box_B r=e^{-2u}r''$ and
$|\nabla_Br|^2=e^{-2u}(r')^2$. The direct calculation applies
already to $C^2$ metrics. In particular both flat collars have scalar
zero. If $A_j,R_j$ bound $|A^{(j)}|,|r^{(j)}|$ for $j=1,2$, then
\begin{equation}\label{scalarcap}
 B_0=\frac2{r_{\min}^2}+A_{\min}^{-2}
 \left[2\left(\frac{A_2}{A_{\min}}+
 \frac{A_1^2}{A_{\min}^2}\right)+\frac{4R_2}{r_{\min}}+
 \frac{2R_1^2}{r_{\min}^2}\right]
\end{equation}
bounds the absolute scalar on the bare prior.

For the conformal subclass $r=r_0 A$, the entire metric is
conformal to flat spherical Minkowski space. Using
$r'/r=1/r_0+u'$ and $r''/r=u''+(u')^2+2u'/r_0$ in
\eqref{scalarfull} gives
\begin{align}
 \mathcal S_g&=-6e^{-2u}(u''+2u'/r_0+(u')^2)\notag\\
 &=-3\frac{b''}{b^2}-6\frac{b'}{r_0 b^2}
        +\frac32\frac{(b')^2}{b^3},\qquad b=A^2.\label{scalarconf}
\end{align}
In particular $b=1,b'=0$ implies $\mathcal S_g=-3b''$ exactly,
even when the second derivative is not small. This is an invariant
scalar and includes the lower-order terms of the physical metric,
rather than a coordinate derivative used as a proxy.

\subsection{Compensation, point separation and matching lower bound}
We refine the conformal perturbation \eqref{lowergeom}.
Choose a smooth real cutoff $\chi\in C_c^\infty(-1,1)$ equal to one
near zero and $\psi(s)=s^4\chi(s)/24$; thus
$\psi''(0)=\psi'''(0)=0$, $\psi''''(0)=1$.
Fix $h_0\in(0,1]$ with $[x_*-h_0,x_*+h_0]\subset I$.
Let $\beta=0$ for the bare prior and $\beta=\alpha$ for the
strengthened one, and for $0<h\le h_0$ set
\begin{equation}\label{curvbump}
 e_h=\gamma h^{2+\beta}\psi''((x-x_*)/h),\quad
 b_h=1+e_h,\quad A_h=\sqrt{b_h},\quad
 r_h=r_0 A_h,\quad c_h=r_0^{-2}.
\end{equation}
The reference is $A_*=1,r_*=r_0,V_*=0$. For $j\le2$,
$\norm{e_h^{(j)}}\le\gamma h^{2+\beta-j}\norm{\psi^{(j+2)}}$.
Choose $0<\gamma\le1$ with $\gamma\norm{\psi''}\le1/2$.
Using
\[
 A_h'=\frac{b_h'}{2A_h},\qquad
 A_h''=\frac{b_h''}{2A_h}-\frac{(b_h')^2}{4A_h^3},
 \qquad \frac{r_h''}{r_h}=\frac{A_h''}{A_h}
                         +\frac{2A_h'}{r_0 A_h},
\]
the metric $C^2$ deviations and radial term are bounded by
$C_g\gamma$ and $C_d\gamma$, respectively, with fixed constants.
These follow by inserting $h\le1$, $\gamma^2\le\gamma$,
$A_h\ge1/\sqrt2$, $R\le r_0\le R+L$ in the displayed derivatives
and $r_h-r_0=r_0(A_h-1)$.
Use the same physical compensator as \eqref{lowerV},
\begin{equation}\label{curvV}
 V_h=(\mu_0-r_h''/r_h)/b_h-\mu_0 .
\end{equation}
It is a single smooth ordinary scalar potential in this world and
zero away from the bump. Its sup norm is bounded by
$C_V\gamma$, $C_V=2(\mu_0\norm{\psi''}+C_d)$.
Choose $\gamma$ smaller if necessary so $C_g\gamma\le\rho_g$ and
$C_V\gamma\le\min(\rho_V,\mu_0/2)$.
Both masses then have positive effective mass squared and both
collars remain exactly calibrated. Large nuisance derivatives are legal.

For $\beta=\alpha>0$, global zero extension of the bump gives
$[e_h'']_\alpha\le\gamma[\psi'''']_{C^{0,\alpha}(\mathbb R)}$.
The other seminorms obey
$[e_h']_\alpha\le L^{1-\alpha}\norm{e_h''}$ and
$[e_h]_\alpha\le L^{1-\alpha}\norm{e_h'}$.
The product rule for seminorms,
$[fg]_\alpha\le\norm f[g]_\alpha+\norm g[f]_\alpha$,
and $[F(b)]_\alpha\le\sup_{[1/2,3/2]}|F'|[b]_\alpha$
bound the seminorms in the displayed formula for $A_h''$.
Then
\[
 [r_h'']_\alpha\le(R+L)[A_h'']_\alpha+
 L^{1-\alpha}\norm{A_h''}+2[A_h']_\alpha .
\]
All these bounds are fixed multiples of $\gamma$, including
across support and collar edges and at $\alpha=1$. Decrease $\gamma$
once to meet \eqref{holdercap}. It remains positive, independent of
$h,\delta,\Delta$.

The compensation is at the same reference mass in the two worlds:
$r_h''/r_h+b_h(\mu_0+V_h)=\mu_0$. Therefore for every $\ell$,
$q_{\mu_0\ell,h}=\mu_0+\lambda_\ell r_0^{-2}$ exactly.
The selected reference channel and angular channel have identical
full reads, including the calibrated physical normal factor.
For the higher mass,
$q_{M,h}-q_{M,*}=\Delta e_h$. Its signed double primitive is
\begin{equation}\label{curvprim}
 \Ptwo(q_{M,h}-q_{M,*})(y)
 =\Delta\gamma h^{4+\beta}\psi((y-x_*)/h).
\end{equation}
Indeed its second derivative is the potential difference and
its anchored value and first derivative at zero vanish. Both moments
cancel, so the primitive returns to zero beyond the bump; this does
not imply compact support of the actual tail in time.
By Lemma~\ref{lem:primitive}, the distance of the complete three
clean traces lies between
$c_R\gamma\norm\psi\,\Delta h^{4+\beta}$ and
$C_1\Delta h^{4+\beta}$, $C_1=C_R\gamma\norm\psi>0$.
This uses the full nonlinear trace, including both tails, not
a linearized response plus a gap-independent error.

At $x_*$, $b_h=1,b_h'=0,b_h''=\gamma h^\beta$; the areal radius
and lapse values coincide with the reference there.
Equation~\eqref{scalarconf} gives the exact signed separation
\begin{equation}\label{curvsep}
 \mathcal S_{g_h}(x_*)-\mathcal S_{g_*}(x_*)=-3\gamma h^\beta .
\end{equation}
For $\delta>0$, choose
$h=\min\{h_0,(2\delta/(C_1\Delta))^{1/(4+\beta)}\}$.
The midpoint of the full clean record vectors is compatible
with both worlds under the noise cap. The triangle inequality
forces risk at least $3\gamma h^\beta/2$, for either loss.
For $\beta=0$ this is $a_0=3\gamma/2$ at every positive noise.
For fixed $\Delta>0$, $h\downarrow0$ gives discontinuity at the flat
record. The zero output has risk at most \eqref{scalarcap}.
At zero noise Theorem~\ref{main} recovers the exact $C^2$ geometry
and hence the scalar; there is no contradiction.

For $\beta=\alpha$, writing $z=\delta/\Delta$ and
$p=\alpha/(4+\alpha)$, we have
\[
 h^\alpha=\min\{h_0^\alpha,(2/C_1)^p z^p\}
 \ge\min\{h_0^\alpha,(2/C_1)^p\}\min\{1,z^p\}.
\]
This proves the asserted lower bound with
$a_\alpha=(3\gamma/2)\min\{h_0^\alpha,(2/C_1)^p\}$,
uniformly over joint paths and including saturation.

\subsection{Stable two-jets and scalar under the Hölder cap}
Consider two worlds compatible with one observed record. Write
$\mathfrak d$ for their signed difference. Their clean trace
distance is at most $2\delta$. Subtract the three signed primitives
as in \eqref{primbc}:
\begin{equation}\label{curvprimbc}
 \norm{\Ptwo\mathfrak d b}\le \frac{4\delta}{c_R\Delta},
 \qquad
 \norm{\Ptwo\mathfrak d c}\le\frac{2\delta}{c_R}.
\end{equation}
The common radial and nuisance terms disappear before taking
derivatives; the angular gap is 2, not the mass gap.
For $v=\mathfrak d b$ or $\mathfrak d c$, the fixed geometry
bounds and \eqref{holdercap} give a uniform $B$ bounding all
three sup jets and $[v'']_\alpha$. For example
$(r^{-2})''=6r^{-4}(r')^2-2r^{-3}r''$, so product and
composition seminorm bounds on compact positive ranges apply
to $c=A^2r^{-2}$. Lower derivative seminorms follow from bounded
derivatives and the finite interval length. Both differences
and their jets up to order two vanish identically on the collars,
including their endpoints by continuity.

Put $H=\Ptwo v$ and $S=\norm H$. Then $H\in C^4$ and
$H^{(j)}=v^{(j-2)}$ for $j=2,3,4$. Define
$D_hH(x)=H(x+h/2)-H(x-h/2)$. Repeated application of the
fundamental theorem of calculus yields the exact average
\begin{equation}\label{diffavg}
 h^{-j}D_h^jH(x)
 =\int_{[-1/2,1/2]^j}
 H^{(j)}(x+h(s_1+\cdots+s_j))\,\dd^j s .
\end{equation}
For $j=2,3,4$ the algebraic stencil has coefficient absolute
sum $2^j/h^j$; the average is positive of mass one and its
arguments lie within $jh/2$ of $x$. In particular the fourth
stencil is
\[
 \frac{H(x+2h)-4H(x+h)+6H(x)-4H(x-h)+H(x-2h)}{h^4}.
\]
For $x\in I$ choose $0<h\le h_c=\min(1,l_-/2,l_+/2)$.
Every argument is on the closed shell, even close to a collar
interface. The bounds on $v',v''$ and $[v'']_\alpha$ give
\begin{align}
 |v(x)|&\le 4S/h^2+Bh,\notag\\
 |v'(x)|&\le 8S/h^3+3Bh/2,\notag\\
 |v''(x)|&\le16S/h^4+B(2h)^\alpha.\label{curvstencil}
\end{align}
On collars the jets themselves are zero (the primitive need not
be zero on the outer collar). No fifth derivative is presumed,
even at $\alpha=1$. With $h\le1$ the combined max jet bound is
$16S/h^4+B'h^\alpha$, $B'=\max(3B/2,2^\alpha B)$.
Set $K=\max(4/c_R,2\Delta_0/c_R)$ so $S\le Kz$ for both
coefficients by \eqref{curvprimbc}. If $0<z\le h_c^{4+\alpha}$,
take $h=z^{1/(4+\alpha)}$. If $z>h_c^{4+\alpha}$, use the uniform
jet bound $B$ instead. With
$C_I=\max(16K+B',Bh_c^{-\alpha})$ this proves
\begin{equation}\label{curvjets}
 \max\{\|\mathfrak d b\|_{C^2},\|\mathfrak d c\|_{C^2}\}
 \le C_I\min(1,z^p)
\end{equation}
in max-jet norm. At $z=0$, vanishing primitive implies equality of
$v$ and its jets. This is a bound between true feasible worlds,
not differentiation of contaminated traces.

To transfer all lower jets to physical curvature, use
$A=\sqrt b$, $r=\sqrt{b/c}$. For either smooth function $f(b,c)$,
\begin{align*}
 f'&=f_b b'+f_c c',\\
 f''&=f_b b''+f_c c''+f_{bb}(b')^2+2f_{bc}b'c'+f_{cc}(c')^2 .
\end{align*}
The six jet coordinates $(b,c,b',c',b'',c'')$ lie in a fixed
compact rectangular box whose first two intervals are separated
from zero. Formula~\eqref{scalarfull} composed with these maps
is smooth on this box, so the sum of absolute partial derivatives
has a finite supremum $C_{\mathcal S}$. The line segment between
any two jet vectors stays in the box, regardless of whether the
intermediate jets are themselves generated by physical worlds.
The mean-value bound and \eqref{curvjets} yield
\[
 \norm{\mathcal S_g-\mathcal S_{\tilde g}}
 \le C_{\mathcal S} C_I\min(1,z^p).
\]

For every bounded data triple select one actual admissible world
from its nonempty compatibility set by a fixed choice function
and output that world's scalar (or its value at $x_*$).
If the set is empty, return zero. For every legal observation
the true world belongs to the set. The diameter bound controls
distance to the selected world, so this is a total deterministic
estimator attaining the upper rate with
$B_\alpha=C_{\mathcal S}C_I$ (or a larger fixed constant).
Neither compactness of the nuisance prior nor attainment of a
best-fit infimum is required. At zero noise the selected scalar
is exact; at large relative noise the bound saturates.
At $\alpha=1$ the power is $1/5$. This finishes
Theorem~\ref{thm:curv}. No stability estimate for the individual
rough potentials or the noisy nuisance is used or obtained.

\section{Predetermined exact time tags: a supremum lower bound}\label{sec:tags}
\begin{theorem}[Finite-tag supremum lower bound]\label{thm:tags}
On a sup-loss target containing an interval strictly within $I$,
for any predetermined $n\ge1$ scalar time samples per channel of the three selected
traces, even with exact readings, every deterministic estimator has
worst-case scalar error at least $c(n+1)^{-\beta}$, where
$\beta=\alpha$ on the strengthened prior and $\beta=0$ on the bare
prior. The positive constant is independent of the menu and $n$,
under the same nondegenerate slack assumptions.
\end{theorem}
\begin{proof}
Fix a closed interval of length $D>0$ strictly inside the target and
$I$, decreasing $D$ if necessary. Put $N=n+1$ and $h=D/(4N)\le1$,
and place centers $x_j$ separated by $4h$ with closed half-width-$h$
supports in the interval (for example, at $(4j-2)h$ from its left
endpoint). For $a\in[-1,1]^N$ put
\[
 b_a=1+\gamma h^{2+\beta}\sum_{j=1}^N a_j
        \psi''((x-x_j)/h),\qquad
 A_a=\sqrt{b_a},\qquad r_a=r_0 A_a,
\]
and use $V_a=(\mu_0-r_a''/r_a)/b_a-\mu_0$.
Because the supports are disjoint, the sup bounds through two
derivatives do not grow with $N$. For $\beta=\alpha$, the globally
zero-extended single-bump seminorm controls two points in one
support, or one in a support and one outside every support.
For points in distinct supports, let $d_1,d_2$ be distances to
the intervening support edges. They add to at most the distance
between the points. The second derivative is zero on the edges;
its difference is bounded by
\[
 \gamma[\psi'''']_\alpha(d_1^\alpha+d_2^\alpha)
 \le 2^{1-\alpha}\gamma[\psi'''']_\alpha |x-y|^\alpha .
\]
This covers $\alpha=1$ as well. A fixed decrease of $\gamma$ independent
of $N$ fits all earlier seminorm, slack and positivity bounds.
All reference-mass reduced potentials agree with the flat ones;
only the higher-mass channel varies. Its potential difference
between $a$ and $a'$ is $\Delta(b_a-b_{a'})$. By the upper bound in
Lemma~\ref{lem:primitive}, its full record depends continuously on
$a$ in the sup norm. Thus the vector of $n$ predetermined exact
scalar sample values is a continuous map $T$ from
$\partial[-1,1]^N$ into $\mathbb R^n$. Times and channels may repeat
or be endpoints.

The cube boundary is antipodally homeomorphic to $S^n$ by
$z\mapsto z/\|z\|_\infty$, with inverse $a\mapsto a/\|a\|_2$.
The Borsuk--Ulam theorem \cite{matousek} gives a boundary coefficient
$a$ with $T(a)=T(-a)$. Some $|a_j|=1$. At its center, both worlds
have $b=1,b'=0$, and opposite $b''=\pm\gamma h^\beta a_j$.
By \eqref{scalarconf} the scalar gap has absolute value
$6\gamma h^\beta$ at this center, so any estimator of the same tag
vector incurs sup error at least
\[
 3\gamma\left(\frac{D}{4(n+1)}\right)^\beta .
\]
This proves the result for every predetermined menu, even a clustered
one.
\end{proof}
If a tag returns all three selected readings at one time, only one
reading can vary in this construction, so $n$ such time tags still
lead to the same dimension count. The separating center is found
after applying Borsuk--Ulam and need not be a preassigned point.
This theorem supplies a sup-loss lower bound, not a finite-tag pointwise
statement, adaptive result, or statement about finite exposure or arbitrary
measurement functionals. The next section derives the gap-uniform upper
and identifies where the full-prior sharp result remains unresolved.

\section{Finite ramp tags with a rough common nuisance}\label{sec:finite}
\subsection{Experiment and quantitative statement}
We retain exactly the three reduced potentials of \eqref{q},
\[
 b=A^2,\quad c=A^2/r^2,\qquad
 q_0=r''/r+b(\mu_0+V),\quad
 q_M=q_0+\Delta b,\quad q_J=q_0+2c .
\]
In particular, although the nuisance is shared within each world, it
may differ between worlds. There is no common modulus of continuity
for $V$. The bound \eqref{Q} applies uniformly to all three potentials.
Assume the geometric cap \eqref{holdercap}. Fix a supremum-loss
target containing an interval strictly inside the free interior $I$.
The finite observations consist of $n\ge1$ predetermined scalar
time tags per channel, with arbitrary absolute errors of magnitude
at most $\delta$ in the calibrated residual units of \eqref{read}.
The menus may differ between channels. Define
$\mathcal R_n(\delta,\Delta)$ as the infimum of worst-case scalar
supremum loss over all such deterministic menus and estimators.
The origin has known residual zero and needs no measurement.
There is no assumption of statistical independence of errors.

\begin{theorem}[Gap-uniform finite-record bounds]\label{thm:finite}
Put $p=\alpha/(4+\alpha)$ and $z=\delta/\Delta$.
For $\delta\ge0$, $0<\Delta\le\Delta_0$, and $n\ge1$,
there are fixed constants $0<c_f\le C_f<\infty$ such that
\begin{equation}\label{finite-risk}
\begin{split}
 c_f\min\{1,\max((n+1)^{-\alpha},z^p)\}
 &\le \mathcal R_n(\delta,\Delta)\\
 &\le C_f\min\{1,\max(n^{-2p},z^p)\}.
\end{split}
\end{equation}
The upper bound uses the common uniform menu
$t_k=2kL/n$, $1\le k\le n$, in all three channels and holds on
the entire closed shell without the slack hypothesis. The lower bound
requires the positive slack of Sections 2 and~\ref{sec:curvature};
it holds for any predetermined menus, including differing or
clustered times. All constants may depend on fixed prior scales,
$\alpha$, and the target clearance, but not on $n,\delta,\Delta$.

If instead the reference reduced potential $q_0$ is fixed and known,
the same uniform menu attains
\begin{equation}\label{fixed-risk}
 C_f'\min\{1,\max(n^{-\alpha},z^p)\}.
\end{equation}
This is an upper bound on that restricted prior, without any
regularity assumption on the fixed reference beyond continuity and
the sup cap. It is matching for the restriction $q_0=\mu_0$ with
the stated slack. No matching lower is claimed for every arbitrary
fixed reference. The bare $C^2$ prior has order-one supremum risk
for every finite $n$, even at exact data, under slack.
\end{theorem}

The full-prior finite-record bounds are not matching. At $\alpha=1$,
for example, the noiseless upper is $O(n^{-2/5})$ and the lower is
$\Omega((n+1)^{-1})$. The sampling term in the upper bound is
independent of the mass gap, even along paths with $\Delta\downarrow0$.
For $z\downarrow0$ the count $n\gtrsim z^{-1/2}$ suffices to attain
the continuous-record order. The lower bound requires
$n+1\gtrsim z^{-1/(4+\alpha)}$ for that order; sufficiency at this
smaller count is not established on the full prior.

\subsection{A derivative-free relative averaged-kernel estimate}
We need a strengthening of the uniform estimate in
Section~\ref{sec:kernel}: a difference bound for the actual
averaged kernel $J[q_1,p_1]=E_{xx}$ of two potentials.
Here $p_1,q_1$ are potential arguments, not the exponent $p$.

\begin{lemma}[Lipschitz averaged kernel]\label{lem:relative}
For any two pairs $(q_1,p_1)$ and $(q_2,p_2)$ of real continuous
potentials in the sup ball of radius $Q$, the closed-triangle
averaged kernel of \eqref{signed} obeys
\begin{equation}\label{lipJ}
 \norm{J[q_1,p_1]-J[q_2,p_2]}
 \le C_J(\norm{q_1-q_2}+\norm{p_1-p_2}),
\end{equation}
where $C_J$ depends only on $Q,L$.
\end{lemma}
\begin{proof}
Use the actual characteristic equation \eqref{goursat}, with
the previously defined $N_0,N_1,N_2,N_3$ and $M_*$.
For a single potential perturbation with
$\epsilon=\norm{q-\tilde q}$, the difference equation has forcing
bounded by $(L+L^2N_0)\epsilon$ and the same resolvent norm
$e^{QL^2}$, by the separately ordered simplices.
Consequently the bounds for $K$ and its first partials are
\[
 \norm{K-\tilde K}\le L_K\epsilon,
 \qquad L_K=(L+L^2N_0)e^{QL^2},
\]
\[
 \max_{j=u,v}\norm{K_j-\tilde K_j}\le L_1\epsilon,
 \qquad L_1=\tfrac12+2L(N_0+QL_K).
\]
The latter follows directly by subtracting the moving-limit
formulas \eqref{Ku}--\eqref{Kv}. Define
\[
 P_0=N_0+QL_K,\quad
 L_2=6P_0+4L(N_1+QL_1),\quad L_3=L_2+2P_0 .
\]
For smooth potentials the exact pure-derivative decompositions
\eqref{pure}--\eqref{Rv} give
\[
 \max(\norm{\mathfrak d R_u},\norm{\mathfrak d R_v})
 \le L_2\epsilon,
\]
where $\mathfrak d$ denotes comparison with $\tilde q$.
Indeed every endpoint product $qK$ has difference at most
$P_0\epsilon$, and each integrand $q(K_u+K_v)$ has difference
at most $2(N_1+QL_1)\epsilon$. There are at most six endpoint
products and total integration length at most $2L$.
At $u=v$ the moving endpoint terms vanish by $K(v,v)=0$.
Also $\norm{\mathfrak d K_{uv}}\le P_0\epsilon$ by its
exact mixed equation. These statements concern only the
remainders, not the uncontrolled pure derivatives themselves.

Write $\rho=y-x$, $s=2\rho$ and
$T_j(\theta)=K_j(x+\rho\theta,\rho\theta)$.
By \eqref{Txx}, the regular part of $T_{j,xx}$ has norm at most
$N_3$ and difference at most $L_3\epsilon$.
Its two derivative terms are
$-(1-\theta)^2q_j'(x+\rho\theta)/2$ and
$\theta^2q_j'(\rho\theta)/2$. For $\rho>0$ use
\[
 \int_0^a P(\theta)q_j'(c_0+\rho\theta)\dd\theta
 =\frac{[P(\theta)q_j(c_0+\rho\theta)]_0^a
 -\int_0^a P'(\theta)q_j(c_0+\rho\theta)\dd\theta}{\rho}.
\]
This is linear in the undifferentiated potential. For the single
tails the weights are $(1-\theta)^3$ and $(1-\theta)\theta^2$,
$a=1$; for the double tail the weights are
$(1-\theta-\eta)(1-\theta)^2$ and
$(1-\theta-\eta)\theta^2$, $a=1-\eta$.
In each pair the first weight has a lower-axis term, and the
second vanishes there. The upper endpoint terms vanish.
In the double tail the other factor $T_{p_1}(\eta)$ is held fixed,
and for its pure derivative we exchange the angles and potentials.
There is no derivative of that other factor in angle integration;
the cross derivative $2T_{q_1,x}T_{p_1,x}$ is regular.
All weights have sup norm at most one and derivative at most three.
The angle formula therefore bounds a singular term by $5Q/\rho$
and its difference by $5\epsilon/\rho$, before its factor $1/2$.

Let $\epsilon_*=\norm{q_1-q_2}+\norm{p_1-p_2}$.
For the exact averages $U,Z$ of \eqref{U}--\eqref{Z},
the following conservative majorants bound their indicated
differences divided by $\epsilon_*$:
\begin{align*}
 U &: L_K, & U_x &: L_1, & U_{xx} &: 2L_3+10/\rho,\\
 Z &: 2N_0L_K/6, & Z_x &: 2(N_0L_1+N_1L_K)/6 .
\end{align*}
For $Z_{xx}$ a majorant is
\[
 2N_0L_3+2N_3L_K+4N_1L_1+10P_0/\rho .
\]
To see the product bounds, expand each factor difference as
$ab-\tilde a\tilde b=(a-\tilde a)b+\tilde a(b-\tilde b)$.
The undifferentiated simplex has weight integral $1/6$.
Each regular pure term in \eqref{Zxx} contributes at most
$N_0L_3+N_3L_K$ and its cross term at most $4N_1L_1$.
In the singular product terms the angle-integrated numerator
is linear in one potential and is multiplied by the other
bounded tail; the preceding product rule gives $5P_0\epsilon_*$
per slice before its $1/2$ factor. Summing both pure derivatives
and the two singular weights gives the displayed loose bound.
The same argument without the other factor gives the single-tail
majorants, with no derivative premise on the perturbations.

The actual combination \eqref{Exx} is
\[
 J=8U-8sU_x+s^2U_{xx}+24sZ-12s^2Z_x+s^3Z_{xx}.
\]
Since $s^2/\rho=4\rho$ and $s^3/\rho=8\rho^2$, all apparent
singular difference bounds are integrable and in fact uniformly
bounded on the closed triangle. One admissible constant is
\begin{align*}
 C_J={}&8L_K+16LL_1+8L^2L_3+40L
       +48L(2N_0L_K/6)\\
 &+48L^2\bigl(2(N_0L_1+N_1L_K)/6\bigr)\\
 &+8L^3(2N_0L_3+2N_3L_K+4N_1L_1)+80L^2P_0 .
\end{align*}
It is not optimized. At the diagonal,
$J(y,y)=4(K_{q_1}(y,0)+K_{p_1}(y,0))$ as in \eqref{diag};
every singular term in the full expression tends uniformly to zero,
including at the corner.

Finally approximate each continuous potential by bounded smooth
ones using constant extension and nonnegative smoothing.
The first partials and derivative-free remainders converge
uniformly by the difference bounds just proved. After angle
integration the singular pieces of $J$ have bounded endpoint
and integral numerators multiplied by $4\rho$ or $8\rho^2$.
Thus they converge uniformly too, extending by zero on the
diagonal. The fundamental-theorem identities for $E$ and $E_x$
in the proof of Lemma~\ref{lem:primitive} pass to the limit
on every fixed-$y$ interval, identifying the limit as the
continuous second $x$ derivative of the actual averaged kernel.
The Lipschitz inequality for the smooth pairs passes to the
same limit. No common approximation rate over the potential ball
and no physical realization of the smooth approximants is needed.
\end{proof}

\subsection{Reference control and exact species subtraction}
For the upper bound put $d=L/n$, $y_k=kd$, $t_k=2y_k$.
Compare two actual admissible worlds, marked by $+$ and $-$,
compatible with the same three noisy nodal vectors. For
$i=0,M,J$ write
\[
 H_i=\Ptwo(q_i^+-q_i^-),\quad
 D_i(y)=F(q_i^+)(2y)-F(q_i^-)(2y),\quad
 J_i=J[q_i^+,q_i^-].
\]
Then $|D_i(y_k)|\le2\delta$, including the known zero at $k=0$,
and the exact Wronskian equations are
\begin{equation}\label{nodal-reference}
 D_i(y)=-2H_i(y)-\int_0^y J_i(y,x)H_i(x)\dd x .
\end{equation}
The reference trace need not have four derivatives.
By \eqref{Ftail}, differentiating the \emph{clean} response twice
in $y$ gives $4B_{q,x}(0,2y)=4K_{q,u}(y,y)$, since
$K_u+K_v=0$ along $u=v$. Thus $\norm{D_0''}\le8N_1$.
The linear interpolant on each cell has sup norm at most
$2\delta$, and the endpoint-zero interpolation error for a $C^2$
function is bounded by $d^2\norm{D_0''}/8$. For instance,
comparison with the quadratic vanishing at the cell endpoints,
whose second derivative has magnitude $\norm{D_0''}$, yields this
bound with no continuity modulus. Lemma~\ref{lem:primitive} gives
\begin{equation}\label{ref-bound}
 \norm{D_0}\le2\delta+N_1d^2,\qquad
 \norm{H_0}\le c_R^{-1}(2\delta+N_1d^2).
\end{equation}
The data are $D_0$ nodes, not $H_0$ nodes.

Let $\eta_M=\Delta$, $\eta_J=2$ and $v_M=b$, $v_J=c$.
Set $G_i=\Ptwo(v_i^+-v_i^-)$ for $i=M,J$.
Within each world $q_i-q_0=\eta_i v_i$, so that
$H_i-H_0=\eta_iG_i$ exactly. Subtract the reference equation
in \eqref{nodal-reference} and only then divide by $\eta_i$:
\begin{align}
 \frac{D_i-D_0}{\eta_i}
 &=-2G_i-\int_0^y J_i(y,x)G_i(x)\dd x-B_i(y),\label{relative-eq}\\
 B_i(y)&=\int_0^y\frac{J_i(y,x)-J_0(y,x)}{\eta_i}
                         H_0(x)\dd x .\label{Brelative}
\end{align}
By Lemma~\ref{lem:relative}, if $U_i$ is a fixed prior bound
on $\norm{v_i}$ (not on the nuisance), then
\begin{equation}\label{Bbound}
\begin{split}
 \norm{(J_i-J_0)/\eta_i}&\le2C_J U_i,\\
 \norm{B_i}&\le2LC_J U_i c_R^{-1}(2\delta+N_1d^2).
\end{split}
\end{equation}
Indeed, the compared arguments of the two kernels shift from
$q_0^\pm$ to $q_i^\pm$ in the \emph{same} world by
$\eta_i v_i^\pm$. There is no assumption of a small sup
difference between nuisances in the two worlds.

For a short proof of the weaker full-prior bound, write
$Z_i^{\rm rel}=(D_i-D_0)/\eta_i$. The first-partial difference
estimate in Lemma~\ref{lem:relative} bounds the second $y$
derivative of each normalized same-world trace shift by $4L_1U_i$.
Consequently $\norm{(Z_i^{\rm rel})''}\le8L_1U_i$.
At the nodes $|Z_i^{\rm rel}|\le4\delta/\eta_i$.
The same linear interpolation yields
$\norm{Z_i^{\rm rel}}\le4\delta/\eta_i+L_1U_i d^2$.
Applying the integral Gronwall comparison of \eqref{constants}
to \eqref{relative-eq} with \eqref{Bbound} proves
\begin{equation}\label{Gweak}
 \norm{G_M}+\norm{G_J}\le C(z+d^2),
\end{equation}
since $\delta\le\Delta_0 z$ and $\delta/2\le\Delta_0 z/2$.
In particular there is no $d^2/\Delta$ term: interpolation
of the individual traces followed by division would not give
this uniform result.

\subsection{Discrete Volterra estimate for smooth geometric primitives}
The following stronger structural bound does not interpolate either
the rough relative kernel or its action $B_i$.
\begin{lemma}[Nodal primitive stability]\label{lem:nodal}
Let $G=\Ptwo v$ with a fixed $C^{2,\alpha}$ cap on $v$ and
let $J$ be a bounded Volterra kernel with $\norm J\le M_*$.
If at all uniform nodes $0=y_0<\cdots<y_n=L$,
\[
 \left|2G(y_k)+\int_0^{y_k}J(y_k,x)G(x)\dd x\right|\le e
 \quad(e\ge0),
\]
then $\norm G\le C_d(e+d^{4+\alpha})$, where $C_d$ depends
only on the fixed caps and $L,\alpha$, not on the grid or $e$.
\end{lemma}
\begin{proof}
Only the geometric primitive $G$ belongs to $C^{4,\alpha}$,
with $[G^{(4)}]_\alpha=[v'']_\alpha$.
For $n\ge4$ choose, at any $y$, five consecutive grid nodes
whose span contains $y$ and whose distances from it are at most
$4d$, also at the endpoints. Their degree-four Lagrange basis
has absolute coefficient sum at most $\Lambda=5\cdot4^4$:
upon rescaling to unit spacing each denominator is a product
of nonzero integer differences and each numerator is bounded
by $4^4$. Expand $G$ at $y$ through degree four.
Integral Taylor remainder of each value has magnitude at most
$[G^{(4)}]_\alpha |x-y|^{4+\alpha}/24$, using the difference of
fourth derivatives under the integral. Reproduction of polynomials
therefore yields
\[
 |G(y)-\textstyle\sum_j\ell_j(y)G(y_j)|
 \le C_H d^{4+\alpha},
 \qquad C_H=\Lambda 4^{4+\alpha}[G^{(4)}]_\alpha/24 .
\]
Here $\ell_j$ are the five Lagrange polynomials.
Define $W=\sup_y e^{-\lambda y}|G(y)|$ for $\lambda>0$.
At a node the assumed equation implies
\[
 e^{-\lambda y_k}|G(y_k)|\le e/2+M_*W/(2\lambda),
\]
because $\int_0^{y_k}e^{-\lambda(y_k-x)}\dd x\le1/\lambda$.
Weighting the interpolation bound then gives
\[
 W\le\Lambda e^{4\lambda d}(e/2+M_*W/(2\lambda))
           +C_H d^{4+\alpha}.
\]
Choose $\lambda=\max(1,4\Lambda M_*)$ and $4\lambda d\le\log 2$.
The coefficient of $W$ on the right is at most $1/4$.
Absorb it and multiply by $e^{\lambda L}$. For the remaining
coarse grids (including $n<4$), $d$ has a fixed positive lower
bound, so enlarge $C_d$ using $\norm G\le L^2\norm v/2$.
The interpolation stencil is a proof of a diameter bound between
feasible worlds, not a measurement adaptation. No quadrature rule
or kernel derivative bound has been used.
\end{proof}

Apply the lemma at the actual nodes of \eqref{relative-eq}.
The fixed geometric caps imply a common $C^{2,\alpha}$ cap on
$v_i^+-v_i^-$ by the product and composition rules used in
Section~\ref{sec:curvature}. The origin satisfies the hypothesis
by anchoring and the remaining nodes satisfy it with
$e=4\delta/\eta_i+\max_k|B_i(y_k)|$.
It follows that
\begin{equation}\label{Gstrong}
 \norm{G_i}\le C\bigl(\delta/\eta_i+d^{4+\alpha}
                         +\max_k|B_i(y_k)|\bigr).
\end{equation}
Using \eqref{Bbound} gives \eqref{Gweak} again, since $d\le L$.
The smooth-primitive inverse itself has retained the full
interpolation order $4+\alpha$.

\subsection{Transfer to physical curvature and deterministic risk}
Apply the actual centered stencils \eqref{diffavg}--\eqref{curvstencil}
to $G_i=\Ptwo(v_i^+-v_i^-)$.
Writing $S=\norm{G_i}$ and $v=v_i^+-v_i^-$, the uniform bound for
$0<a\le\min(1,l_-/2,l_+/2)$ is
\[
 |v|\le4S/a^2+Ba,\qquad |v'|\le8S/a^3+3Ba/2,\qquad
 |v''|\le16S/a^4+B(2a)^\alpha
\]
on the free interior. The differences and their jets vanish on the
collars. These are differences of the geometric primitive, not
derivatives of measured traces. With $X=z+d^2$ and
$a=X^{1/(4+\alpha)}$ when this lies within the fixed clearance,
\eqref{Gweak} implies
\[
 \max(\|b^+-b^-\|_{C^2},\|c^+-c^-\|_{C^2})
 \le C\min(1,X^p).
\]
For larger $X$ use the uniform jet cap, increasing the fixed
constant; if $X=0$, the primitives and jets agree.
Recall the actual four-dimensional scalar \eqref{scalarfull},
\[
 \mathcal S_g=2/r^2-A^{-2}
 \bigl[2(\log A)''+4r''/r+2(r'/r)^2\bigr].
\]
With $A=\sqrt b$, $r=\sqrt{b/c}$, this is a smooth function of the
six jets $(b,c,b',c',b'',c'')$ on a fixed compact box with $b,c$
separated from zero. Its bounded first derivatives there give the
same order for the scalar diameter, by the mean-value comparison
of Section~\ref{sec:curvature}.

Select an actual admissible world from each nonempty compatibility
set by a fixed choice function and return its scalar, or zero on
infeasible vectors. Every true world with allowed errors belongs
to its compatibility set. This defines a deterministic estimator
without assuming compactness of the nuisance prior, attainment of
an optimum fit, or access to any further readings. It is an existence
proof, not a computational reconstruction algorithm.
Since $d=L/n$, $\min(1,(z+d^2)^p)$ is bounded by a fixed
multiple of $\min(1,\max(n^{-2p},z^p))$.

For the fixed-reference restriction, $H_0=0$ exactly, hence
$B_i=0$ in \eqref{Brelative}. Equation~\eqref{Gstrong} then
replaces $X$ throughout this transfer by $z+d^{4+\alpha}$.
Its $p$th power gives the sampling order $d^\alpha$.
The estimator chooses worlds only in this restricted prior.
Equal reference \emph{nodal records} in the full prior do not
imply equality of the reference potentials.

\subsection{Lower bounds and matching restricted comparison}
The compensated examples of Section~\ref{sec:curvature} remain
in the actual finite-data experiment. With $\psi$ the same
compact bump, take $b_h=1+\gamma h^{2+\alpha}\psi''((x-x_*)/h)$,
$r_h=r_0\sqrt{b_h}$ and exactly \eqref{curvV}. The reference
potential stays $\mu_0$ and the angular potential stays
$\mu_0+2/r_0^2$, while the mass-row signed primitive is
$\Delta\gamma h^{4+\alpha}\psi((y-x_*)/h)$.
Thus full clean distance is at most
$C_R\gamma\norm\psi\Delta h^{4+\alpha}$ and scalar separation
at the designated center is $3\gamma h^\alpha$.
The fixed slack and the uniform H\"older bounds proved there
hold for every $h$. Taking $h$ as in that section gives the
continuous lower $c\min(1,z^p)$ for positive noise; restriction
of the common noisy midpoint to any finite menu remains legal.
At zero noise this lower term is zero.

For finite exact tags the complete disjoint-bump construction of
Theorem~\ref{thm:tags} uses $N=n+1$ centers, width $h=D/(4N)$,
and coefficients on $\partial[-1,1]^N$. All $q_0$ and $q_J$
records are identical. Only the $n$ higher-mass readings vary,
regardless of other channel times, and form a continuous map to
$\R^n$. Borsuk--Ulam produces antipodal coefficients with equal
records; at a center with coefficient of magnitude one the
exact scalar gap is $6\gamma h^\alpha$. This gives
$c(n+1)^{-\alpha}$ uniformly in $\Delta$ and in the menu;
the same exact aliases persist with noise. The larger lower
bound proves \eqref{finite-risk}, including saturation. The
separating sphere for this finite lower may depend on the alias,
so it is not a pointwise finite-tag lower. With exponent zero
in the bump prefactor as in the inherited theorem, the lower
is order one on the bare $C^2$ prior; a fixed scalar cap gives
the trivial upper. Both strengthened lower witnesses have
exactly $q_0=\mu_0$, which establishes matching order in that
fixed-reference subclass and finishes Theorem~\ref{thm:finite}.

\subsection{The outstanding full-prior sharp estimate}
The first unresolved term is \eqref{Brelative}, subject to the
\emph{actual} reference constraints
\begin{equation}\label{Bconstraints}
\begin{split}
 2H_0(y_k)+\int_0^{y_k}J_0(y_k,x)H_0(x)\dd x&=-D_0(y_k),\\
 |D_0(y_k)|\le2\delta,\qquad H_0(0)=H_0'(0)&=0,
 \qquad \norm{H_0''}\le2Q .
\end{split}
\end{equation}
The derivative-free estimate proves only $\norm{B_i}\le
C(\delta+d^2)$. A sufficient upgrade in \eqref{Gstrong}
would be $\max_k|B_i(y_k)|\le C(z+d^{4+\alpha})$, or an
observable correction with a residual of that size.
Such a bound is not logically necessary: a larger smooth primitive
bias might still have a sufficiently small two-jet effect on
$v_i^+-v_i^-=G_i''$. The required alternative is a bound at
order $d^\alpha+z^p$ on these geometric two-jets under the full
coupled physical nodal equations. Neither upgrade has been proved.

Two diagnostics delimit the gap. First, \eqref{diag} gives exactly
\[
 \frac{(J_i-J_0)(y,y)}{\eta_i}
 =-2\int_0^y(v_i^+(x)+v_i^-(x))\dd x ,
\]
which is strictly negative for $y>0$ since both coefficients
are positive. The normalized kernel does not vanish pointwise,
but the identity alone says nothing about its actual signed
action on $H_0$.

Second, in the abstract anchored $C^2$ primitive class, tile
cells strictly inside a fixed interval with
$H(y)=d^2\phi((y-y_k)/d)$, where $\phi\ge0$ is nonzero smooth
and compactly supported in $(0,1)$, and extend by zero elsewhere.
This gives zero nodal values, anchored jets, a fixed bound on
$\norm{H''}$ and $\int H\dd y=\Theta(d^2)$.
Against a fixed continuous kernel of one nonzero sign on that
interval its weighted integral also has this order. The diagonal
calculation supplies nearby intervals at a fixed $y>0$.
This is only an abstract quadrature diagnostic. Such primitive
nodes are not the trace nodes in \eqref{Bconstraints}; these
tiled functions have not been realized by compatible physical
worlds and simultaneously matching three-channel records.
The kernel itself depends on those worlds. This does not give
a stronger minimax obstruction.

Finally the clean trace formula explicitly reads
\[
 \frac{\dd^2}{\dd y^2}F(q)(2y)
 =-2q(y)-4\int_0^y q(y-\beta)K_q(y,\beta)\dd\beta .
\]
The leading rough pointwise reference term cancels in a species
difference, but rough nonlinear tails remain. Neither uniform
fourth derivatives of rough traces nor high-order interpolation
of $B_i$ is justified. Only the geometric primitives enjoy
$C^{4,\alpha}$ regularity; no $C^4$ metric prior is imposed.
The full-prior sharp bound remains an open question of this
coupled experiment, not a proved larger obstruction or an
optimality claim for the exponent $2p$.

\section{Normalization diagnostic}
The analytic proof does not use numerical inversion. A useful check of the sign, round-trip scale, and nonlinear product term takes two distinct positive constant reduced potentials $m,n$. These are diagnostic potentials for the universal radial lemma, not necessarily an admissible equal-collar pair.

For the causal untapered ramp, the Laplace solution at a constant reduced potential $m$ is $z^{-2}\exp[-x\sqrt{z^2+m}]$, using the decaying branch for large positive $z$. The normal derivative at zero is $-\sqrt{z^2+m}/z^2$. Subtracting the direct term cancels in a pair, and rationalization gives the transformed difference
\[
 -\frac{m-n}{z^2(\sqrt{z^2+m}+\sqrt{z^2+n})}.
\]
This also equals the transformed negative Wronskian integral on the extended half-line. Expanding for large $z$ gives the first three Taylor coefficients of the trace difference at $t=2y$,
\[
 -(m-n)y^2+(m^2-n^2)y^4/12-(m^3-n^3)y^6/180.
\]
The first two homogeneous terms of the Neumann solution \eqref{goursat} are $-m(u-v)/2$ and $m^2uv(u-v)/4$. Substituting these into \eqref{E}--\eqref{Z}, the terms of degrees three and five in $x,y$ are
\begin{align*}
 E_3&=-x(m+n)(x-y)^2,\\
 E_5&=-\frac{x(x-y)^3}{12}
          [(m^2+n^2)(x+y)+4mnx].
\end{align*}
The $4mnx$ contribution comes from the two leading tails' product. Integrating $-(m-n)E_3$ and $-(m-n)E_5$ from $0$ to $y$ gives precisely the fourth- and sixth-degree trace coefficients above, with $-2\Ptwo(m-n)=-(m-n)y^2$ supplying the first. The diagonal second $x$ derivatives are $-2y(m+n)$ and zero, agreeing with \eqref{diag}. The accompanying exact symbolic checker reproduces these equalities. This diagnostic tests algebraic normalization, not the uniform derivative estimate, admissibility, or the minimax theorem.

A second exact diagnostic computes the full four-dimensional connection and Ricci tensor directly, compares their trace with \eqref{scalarfull}, and substitutes the conformal subclass to recover \eqref{scalarconf}. It checks all centered stencils of orders two, three and four on normalized monomials through their respective degrees, the signed primitive normalization and the compensated channel identities. The curvature checker is independent of the ramp checker; neither replaces the analytic uniform estimates or the topology argument.

\section{Geometric interpretation and relationship to prior work}
Writing
\[
 g=b[-\dd t^2+\dd x^2+c^{-1}\dd\Omega^2]
\]
makes the two independent directions explicit. The angular difference identifies the optical radius $r/A=c^{-1/2}$; the mass difference identifies the lapse square. The shared nuisance may compensate the common radial term but cannot compensate both independent differences. The lower construction changes the overall conformal factor while leaving the optical geometry exactly unchanged. This concerns the conformal class; it is not a direct measurement of a Weyl tensor component. Sup-norm metric accuracy alone does not imply accuracy of its second derivatives or of curvature: Theorem~\ref{thm:curv} proves that bare-prior failure, and identifies the exact regularity-dependent rate once a Hölder cap is imposed. The exact formula for $V$ in \eqref{reconstruct} uses the exact second derivative of $r$ and supplies no noisy sup stability for $V$.

The dynamical half-line construction of Mikhaylov and Mikhaylov \cite[Sec.~3, Eqs.~(3.7)--(3.10)]{mikhaylov} represents a wave control by a traveling front plus a characteristic tail and describes the response convolution. It is a classical context for determining a one-dimensional medium to depth $L$ with data over double time. Their response operator is not the single noisy ramp here, and their differentiable-control domain in the displayed response formula has a zero initial derivative. Our input has a known initial slope, justified by the distributional and finite-energy construction. In stationary terminology a Laplace-domain boundary logarithmic derivative is related to Weyl--Titchmarsh information; we do not assume measurement of a stationary spectral function or invoke a spectral inverse stability theorem.

Daud\'e and Nicoleau \cite[Theorem~1.1 and Eq.~(1.13)]{daude2010} derive fixed-energy inverse scattering for massless Dirac waves in a restricted spherical black-hole metric class using angular-index scattering data and complex angular momentum. The warped spatial metric appearing there is closely related to the optical radius here. In the present setting two unknown positive functions are allowed to vary separately and a continuous shared scalar nuisance is independent of both. The observed field, calibrated boundary, time input, and channel set differ from that stationary scattering problem. Daud\'e, Gobin and Nicoleau \cite[Theorem~1.2 and Corollary~1.3]{daudegobin} obtain local metric analogues of Borg--Marchenko uniqueness from reflection asymptotics as angular momentum grows. That is an important local inverse metric precedent, but not the bounded-error rate for three fixed scalar channels derived here.

Liimatainen and Oksanen \cite[Theorems~1.1--1.2 and Proposition~2.1]{liimatainen} construct nonisometric conformal counterexamples for partial wave data in time-dependent settings; a wave-harmonic conformal factor produces their covariance. In contrast, \eqref{aliasV} and \eqref{lowerV} use an ordinary shared static scalar compensator computed from the true reduced potential. No wave-harmonic conformal factor or general partial-data counterexample is needed. The scalar identity of Dobarro and Ünal \cite[Prop.~2.6(1)]{dobarro} is a geometric formula for pseudo-Riemannian warped products, not an inverse stability result. Our quantitative curvature conclusion uses it together with the exact compensated physical pair and the signed-primitive jet bounds of Section~\ref{sec:curvature}. These comparisons delimit the result rather than asserting generic inverse uniqueness or exhaustive priority.

\section{Conclusion and scope}
For this calibrated spherical shell a single exact ramp is injective for a continuous radial potential; the physical nuisance makes any two fixed individual channels insufficient for the metric, whereas two mass values and the lowest nonzero angular gap suffice in three channels. The signed-primitive estimate based on the full averaged tail controls the joint deterministic sup risk across arbitrary relative-noise and mass-gap paths. The proof uses only a sup bound on the reduced potentials and a $C^2$ geometric prior with explicit slack for the lower examples.

The physical scalar is determined exactly, but its bare $C^2$ minimax risk has a positive jump at zero noise; even a designated interior sphere has this instability. A fixed positive Hölder cap on the second derivatives makes the sharp continuous-record curvature rate $\min(1,(\delta/\Delta)^{\alpha/(4+\alpha)})$, including Lipschitz second derivatives. For finite predetermined ramp tags the relative averaged-kernel comparison and weighted nodal Volterra bound of Section~\ref{sec:finite} give the gap-uniform full-prior upper $\min(1,\max(n^{-2p},z^p))$ and the inherited lower $\min(1,\max((n+1)^{-\alpha},z^p))$ up to fixed constants, where $p=\alpha/(4+\alpha)$ and $z=\delta/\Delta$. They match in the continuous-noise dominated regime $n^{-2}\lesssim z$. The sharper upper $\min(1,\max(n^{-\alpha},z^p))$ is proved only for the fixed-reference restriction and is sharp there when $q_0=\mu_0$ with slack. The relative nuisance term \eqref{Brelative} remains unresolved for the sharp full-prior question; neither a stronger minimax obstruction nor optimality of the weaker upper exponent is established. No pointwise finite-tag lower or adaptive result is asserted.

The theorems do not address finite-exposure averaging, boxcar or Gaussian data models, statistical noise, adaptive or composite probes, horizons, anisotropic or time-dependent geometry, or unknown coordinate calibration. No field equation for the background metric or experimental detector model is imposed. No stable noisy reconstruction of $V$ is claimed. All lengths, times and trace errors are in fixed calibrated units; fixed changes of units only change the constants. No unpublished inverse theorem is required for the results.

\section*{AI assistance disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.
\bibliographystyle{plain}
\bibliography{QCSR_C_Rev3}

@article{mikhaylov,
 author={Mikhaylov, A. S. and Mikhaylov, V. S.},
 title={Boundary control method and {De Branges} spaces. {Schrödinger} equation, {Dirac} system and discrete {Schrödinger} operator},
 journal={Journal of Mathematical Analysis and Applications},
 volume={460}, pages={927--953}, year={2018},
 doi={10.1016/j.jmaa.2017.12.013},
 note={\url{https://arxiv.org/abs/1701.08424}}
}

@article{daude2010,
 author={Daud\'{e}, Thierry and Nicoleau, Fran\c{c}ois},
 title={Inverse scattering at fixed energy in de {Sitter--Reissner--Nordstr\"om} black holes},
 journal={Annales Henri Poincar\'{e}},
 volume={12}, pages={1--47}, year={2011},
 doi={10.1007/s00023-010-0069-9},
 note={\url{https://arxiv.org/abs/1004.1466}}
}

@article{daudegobin,
 author={Daud\'{e}, Thierry and Gobin, Damien and Nicoleau, Fran\c{c}ois},
 title={Local inverse scattering at fixed energy in spherically symmetric asymptotically hyperbolic manifolds},
 journal={Inverse Problems and Imaging},
 volume={10}, number={3}, pages={659--688}, year={2016},
 doi={10.3934/ipi.2016016},
 note={\url{https://arxiv.org/abs/1310.0733}}
}

@article{liimatainen,
 author={Liimatainen, Tony and Oksanen, Lauri},
 title={Counterexamples to inverse problems for the wave equation},
 journal={Inverse Problems and Imaging},
 volume={16}, pages={467--479}, year={2022},
 doi={10.3934/ipi.2021058},
 note={\url{https://arxiv.org/abs/2101.10740}}
}

@article{dobarro,
 author={Dobarro, Fernando and {\"U}nal, B{\"u}lent},
 title={Curvature of multiply warped products},
 journal={Journal of Geometry and Physics},
 volume={55}, number={1}, pages={75--106}, year={2005},
 doi={10.1016/j.geomphys.2004.12.001},
 note={\url{https://arxiv.org/abs/math/0406039}}
}

@book{matousek,
 author={Matou\v{s}ek, Ji\v{r}\'i},
 title={Using the Borsuk--Ulam Theorem},
 publisher={Springer}, year={2003},
 series={Universitext}
}
\end{document}